\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Yin Haining},pdftitle={A Sharp Perron Balance Threshold for Subcubic Graphs}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028 FE01}
\pdfglyphtounicode{parenrightbig}{0029 FE01}
\pdfglyphtounicode{parenleftbigg}{0028 FE03}
\pdfglyphtounicode{parenrightbigg}{0029 FE03}
\pdfglyphtounicode{summationtext}{2211 FE01}
\pdfglyphtounicode{mapsto}{21A6}
\fi

\begin{document}
\begin{center}
{\LARGE\bfseries A Sharp Perron Balance Threshold for Subcubic Graphs\par}
\vspace{0.8em}
Yin Haining\\[2pt]
{\small Independent Researcher}\\
{\small Contact: \href{https://orcid.org/0009-0002-0767-5417}{ORCID 0009-0002-0767-5417}}\\[2pt]
3 January 2027
\end{center}
\begin{abstract}
We characterize every connected subcubic graph of order at least eight whose squared Perron norm ratio does not exceed the value on an infinite diamond ray. As a consequence, for each such order we determine the connected simple graph of maximum
degree at most three whose adjacency Perron vector minimizes the
ratio of its $\ell^1$ and $\ell^2$ norms. Throughout this range
the unique minimizer up to isomorphism is a diamond with a path
attached at one of its degree-two vertices. The order-seven case
already follows from Csikvári and Harangi's work on unrestricted
graphs. We combine their resolvent and path comparison inequalities
with an exact finite certificate that forces the diamond and its
initial path in every sufficiently concentrated subcubic graph.
Rational interval certificates rule out arbitrary later branches
and certify the remaining small orders.
\end{abstract}

\section{Statement and context}

All graphs considered are finite, simple, and connected unless
an infinite path is indicated explicitly. For an adjacency Perron
vector $x>0$, write
\[
  \Gamma(G)=\frac{(\sum_v x_v)^2}{\sum_v x_v^2}.
\]
An isomorphism or a change of scale of $x$ keeps this ratio fixed. For a positive unit Perron vector, the component sum studied by R\"ucker, R\"ucker and Gutman~\cite{rucker} is exactly $\sqrt{\Gamma}$.
The inverse ratio is a measure of eigenvector concentration; for
fixed order $n$, the squared coefficient of variation is
$n/\Gamma(G)-1$ \cite{clark}. Csikvári and Harangi \cite{ch}
proved that the unrestricted minimizer for $n\ge6$ is $K_4$
with an attached path. The attachment vertex has degree four
when the path is nonempty. We examine the degree bound three.

Let $D=K_4-e$. Write $D+P_j$ for $D$ joined by one edge
from a degree-two vertex of $D$ to an end of a new $j$-vertex
path. Use the analogous notation for a triangle with an
attached path.

\begin{theorem}\label{thm:classification}
Let $\beta_\infty=\Gamma(D+P_\infty)$ for the square-summable Perron vector of the infinite diamond ray, as evaluated in \eqref{eq:limit}.
For every connected $n$-vertex graph $G$ of maximum degree at most three, $n\ge8$,
\[
 \Gamma(G)\le\beta_\infty \quad\Longleftrightarrow\quad G\cong D+P_{n-4}.
\]
Every finite diamond path on the right satisfies $\Gamma(G)<\beta_\infty$. Thus it is the unique minimizer up to isomorphism at each such order.
\end{theorem}

Csikvári and Harangi's analysis at the threshold $5.25$
already gives the seven-vertex minimizer and the lower bound
$\Gamma\ge5.25$ for subcubic graphs of order at least eight
\cite[Theorem~1.7 and Section~6.1]{ch}. At the higher threshold $\beta_\infty$ three steps are needed.
For $n\ge10$, the kernel enumeration forces an induced $D+P_4$
whose only possible exit is the path endpoint (Section~\ref{sec:kernel}).
The ray comparisons exclude every subsequent branch and put each finite
diamond path strictly below $\beta_\infty$ (Section~\ref{sec:tail}).
For $n=8,9$, exhaustive enumeration and rational bounds separate the
diamond path from every other graph (Section~\ref{sec:finite}).

\section{The forced initial path}\label{sec:kernel}

Set $\beta=1351/250$.
\begin{lemma}\label{lem:kernel}
If $n\ge10$, $\Delta(G)\le3$ and $\Gamma(G)<\beta$, then $G$ contains an induced $D+P_4$ whose edges to its complement can meet the kernel only at its path endpoint. A maximizing vertex for the Perron vector lies at an original degree-three vertex of the diamond.
\end{lemma}
We prove the lemma in the rest of this section. Suppose $n\ge10$, the maximum degree is
at most three, and $\Gamma(G)<\beta$. Let $\lambda=\rho(G)$
and let $o$ be a vertex maximizing the entries of $x$.
The small-spectral-radius classification in
\cite[Theorem~3.2 and Section~6.1]{ch} excludes $\lambda\le2$
in this range of order and balance. The maximum-degree bound
gives $\lambda\le3$, and the eigenvector equation at $o$ gives
$\deg(o)=3$.

\subsection{A boundary-pair exclusion}

Let $H$ be a proper connected induced subgraph containing
the closed neighborhood $N_G[o]$. Put
$W=N_G[V(H)]\setminus V(H)$ and associate to each $w\in W$
its set $U_w=N_G(w)\cap V(H)$. At the true $\lambda$,
write $P=\det(\lambda I-A_H)>0$ and
$B=(\lambda I-A_H)^{-1}$. Strict Perron monotonicity gives
$\rho(H)<\lambda$, so $B$ is entrywise positive by its
power-series expansion. For nonempty $U\subseteq V(H)$,
put $b_U=B\mathbf{1}_U$ and $a_U=P b_U$.

The restriction of $x$ to $H$ is $\sum_{w\in W} x_w b_{U_w}$.
The square of the sum of its coordinates together with the
coordinates in $W$ expands over pairs $w,z$ with weights $x_wx_z$.
The sum of squared coordinates on $W$ is at most
$x_o\sum_{w\in W}x_w$, which expands over the same pairs
with factors $(b_{U_w}(o)+b_{U_z}(o))/2$ by symmetrization.
It follows that the squared norm ratio of $x|_{V(H)\cup W}$
is at least the minimum over actual pairs $U,V$ of
\[
 \frac{(\sum b_U+1)(\sum b_V+1)}
 {b_U\cdot b_V+(b_U(o)+b_V(o))/2}.
\]
In particular, the ratio for a pair exceeds $\beta$ precisely when
\begin{equation}\label{eq:certificate}
 500(\textstyle\sum a_U+P)(\textstyle\sum a_V+P)
 -1351\bigl(2a_U\cdot a_V+P(a_U(o)+a_V(o))\bigr)>0 .
\end{equation}
Here $a_U=\operatorname{adj}(\lambda I-A_H)\mathbf{1}_U$,
so the left side is a polynomial in $\lambda$.
Let $\lambda_U$ be the spectral radius of $H$ with an extra
vertex of neighborhood $U$. For each actual pair,
$\max(2,\lambda_U,\lambda_V)\le\lambda\le3$ because
these augmented graphs are induced subgraphs of $G$.
If the inequality passes for all pairs in their respective
intervals, the restriction ratio exceeds $\beta$ and
\cite[Lemma~4.3(b)]{ch} gives
$\Gamma(G)\ge\min(\Gamma(x|_{V(H)\cup W}),\,2\lambda+3)>\beta$.
This is the pair argument from the proof of
\cite[Theorem~5.7]{ch} evaluated first at the actual spectrum,
where both the restricted parameter interval and $P>0$ hold.

For the finite certificate, the determinant and adjugate
coefficients are computed over the integers. For $H+U$, a
nonzero integer vector provides a Rayleigh quotient, rounded
down to denominator $10^4$, to bound $\lambda_U$ below.
An approximate iteration only selects the integer vector.
For each pair, take the maximum $L$ of the two rounded bounds
and $2$. Substitute $\lambda=(L+3y)/(1+y)$ and clear
denominators. Strict positivity of all resulting integer
coefficients proves \eqref{eq:certificate} on $[L,3]$, with
the leading coefficient checking the endpoint $3$.
A failure of this sufficient test leaves the pair eligible for
the next enumeration.

\subsection{Complete enumeration of relevant kernels}

Begin with the induced graph on the first six vertices of a
breadth-first traversal from $o$. Label $o$ by $0$ and its
neighbors by $1,2,3$. Enumerating every subset of the ten edges
among the five other vertices and retaining connected subcubic
graphs covers this initial kernel. Let $m$ be its maximum
distance from $o$. Each vertex at distance less than $m$ in
$G$ was already visited, and distances from $o$ inside the
kernel equal those in $G$. Thus outside neighbors can only
touch included vertices at distance at least $m-1$ and of
current degree below three. Let the active set be these eligible
vertices, excluding the saturated root.

For a kernel and active set, the program considers all
nonempty subsets of active vertices of size at most three as
boundary types. If $\Gamma(G)<\beta$, at least one actual
pair, with repetitions allowed, fails the sufficient test.
Adding a vertex of one of its two boundary types therefore
extends the true kernel along at least one enumerated branch.
The updated active set consists of the old active vertices
and the new vertex, with saturated vertices removed. It
still contains every possible endpoint of an outside edge.
The enumeration groups states by rooted isomorphisms preserving
the active set. Both possible boundary types and all their
extensions are invariant under these relabelings.

\begin{center}
\begin{tabular}{lrr}
\toprule
Kernel order & States & States with a failed test\\
\midrule
6 & 40 & 9\\
7 & 14 & 2\\
8 & 4 & 2\\
9, extra boundary extensions & 37 & 0\\
\bottomrule
\end{tabular}
\end{center}

The two surviving eight-vertex states both have shape $D+P_4$.
In the labeling of the certificate, their edge lists (the pair $ij$ denotes one edge) and active sets are
\[
\begin{array}{ll}
01,02,03,15,23,24,34,56,67 & \{1,4,5,6,7\},\\
01,02,03,12,14,23,45,56,67 & \{4,5,6,7\}.
\end{array}
\]
They differ in the location of $o$, at the diamond's path
attachment or at one of its two original degree-three vertices.
In both states the only failed pair consists twice of the
singleton path endpoint. This allows a mixture of that boundary
type and other actual types, so the program also adds one vertex
for every other possible type. Each resulting nine-vertex graph
is still a proper kernel for $n\ge10$. The last row of the
table excludes all such extensions. Hence the end of $P_4$
is the only vertex of the forced kernel with any outside neighbor.

The path attachment vertex $c$ cannot maximize $x$. If $x_c=1$
is maximal, the two diamond vertices of degree three within
$D$ have common value $w=(\lambda-1-2/\lambda)^{-1}\le1$,
so $\lambda\ge1+\sqrt3$. The first two coordinates on the
path satisfy $x_1=\lambda-2w$ and $x_2=\lambda x_1-1$.
When $\lambda>1+\sqrt3$, these imply $x_2>1$. At equality
$w=1$, $x_1=\lambda-2$, $x_2=1$, and
$x_3=\lambda x_2-x_1=2$. Both contradict maximality.
Consequently $o$ is a diamond vertex of degree three within $D$.

\section{Comparisons with the infinite ray}\label{sec:tail}

Let $q\in(0,1)$ solve $q^3+2q-1=0$ and write
$\lambda_\infty=q+q^{-1}$. Normalizing the two diamond
vertices of degree three within $D$ to value one, the
corresponding positive eigenvector on $D+P_\infty$ has
the other diamond values $2/\lambda_\infty$ and $2q$,
followed by path values $2q^2,2q^3,\ldots$. These values
satisfy the adjacency equations and give the infinite-ray
Perron vector by \cite[Lemma~7.2]{ch}. Its squared ratio is
\begin{equation}\label{eq:limit}
 \beta_\infty=
 \frac{(2+2/\lambda_\infty+2q/(1-q))^2}
      {2+4/\lambda_\infty^2+4q^2/(1-q^2)}.
\end{equation}
For the bracket, $t_\infty=1/q$ is the root of $t^3-2t^2-1$
between $2.20556942$ and $2.20556944$, by the integer endpoint
signs and monotonicity. The enclosed range for
\eqref{eq:limit}, with outward rounding, is
$[5.403816603506397207,5.403816738506765381]$.
In particular $\beta_\infty<\beta$.

\subsection{Certificate formulas}

Use $t>1$ with $\lambda=t+1/t$ and, for a finite head $H$, take the resolvent only at $\lambda>\rho(H)$. Since $d\lambda/dt=1-t^{-2}>0$, derivative signs in the interval calculations give the required monotonicity in $\lambda$. Both $D$ and $D+P_2$ strictly contain a triangle as a proper connected subgraph, so their spectral radii exceed two.
Put $W_0=(\lambda-1-2/\lambda)^{-1}$, $X_0=1$,
$X_1=\lambda-2W_0$, $X_2=\lambda X_1-1$, and
$X_3=\lambda X_2-X_1$. For the diamond head $H=D$, the column
of $(\lambda I-A_H)^{-1}$ at the attachment vertex is
$(W_0,W_0,2W_0/\lambda,1)/X_1$. For $H=D+P_2$, the column
at the end of the two-vertex path is
$(W_0,W_0,2W_0/\lambda,1,X_1,X_2)/X_3$.
In each expression, substituting into the adjacency equations
with a unit source at the specified vertex verifies the column.
Let $S$, $T$ be the sum and sum of squares of the column,
respectively, and define
\[
 J(t)=\frac{(S+t/(t-1))^2}{T+t^2/(t^2-1)} .
\]
The certificate subdivides each indicated $t$-interval into cells
of width $10^{-6}$ and encloses each arithmetic operation by
rational interval endpoints at scale $10^{18}$. It evaluates
derivatives using the product and quotient rules on pairs of
intervals for values and derivatives.

\subsection{A finite path stays below the limit}

For $H=D$ the certificate gives $J'(t)>9.10$ and
$(T+1)t-S-t/(t-1)>35.68$ on $[2.18312,2.20557]$.
With $\lambda_0=2.18312+1/2.18312$, the characteristic
polynomial $\lambda^5-6\lambda^3-4\lambda^2+3\lambda+2$
of $D+P_1$ is negative at $\lambda_0$. It is positive for
$\lambda$ sufficiently large, so $\rho(D+P_1)>\lambda_0$.
The finite path spectral parameters lie above that lower
bound and below $\lambda_\infty$
\cite[Section~7 and Lemma~7.5]{ch}. The certified interval
therefore covers the hypotheses of \cite[Lemma~7.5]{ch},
giving $\Gamma(D+P_j)<\beta_\infty$ for every $j\ge1$.

\subsection{Any later branch exceeds the limit}

Suppose $G$ contains the forced kernel and $\Gamma(G)\le\beta_\infty$.
Extend the path whenever its current endpoint has exactly one
outside neighbor. The extension remains induced because no
earlier vertex in the current kernel has an outside neighbor.
A first branch, if any, occurs at distance $\ell\ge4$ from $c$.
Use $H=D+P_2$, let $v$ be the end of that two-vertex path,
and take $k=\ell-2\ge2$ in \cite[Theorem~8.1]{ch}. The
induced subgraph $H+P_k$ now has the required boundary. Attaching an infinite ray to $H=D+P_2$ yields the same infinite graph as attaching that ray directly to the diamond. The vertex $o$ from Lemma~\ref{lem:kernel} is a maximum coordinate of the finite graph and also of the infinite-ray vector above.

The table gives the certified bounds for this application.
Here $t'=2.212$, $t''=2.257$, $c_0=21/20$,
$I=[2.205569,t']$, $I'=[t',t'']$, and
$\lambda'=t'+1/t'$, $\lambda''=t''+1/t''$.
$B$ denotes the resolvent for $H=D+P_2$.
\begin{center}
\begin{tabular}{cll}
\toprule
Condition in \cite[Theorem~8.1]{ch} & Expression & Bound\\
\midrule
(i) & $2\lambda_\infty+3$ & $>\beta_\infty$\\
(ii) & $B_{o,v}(\lambda'')$ & $<0.891$\\
(iii) & $B_{v,v}(\lambda')$ & $>1.155>q$\\
(iv) & $(S+1)^2/(T+1)$ on $I'$ & $>5.604$\\
(v) & $J'(t)$ on $I$ & $>90.93$\\
(vi) & $(S+1+c_0)^2/(T+1+c_0^2)$ on $I$ & $>5.435$\\
(vii) & $(S+1+c_0t)^2/(T+1+c_0^2t^2)$ on $I$ & $>5.653$\\
(viii) & $F_2(t)$ on $I$ & $>1.087>c_0$\\
\bottomrule
\end{tabular}
\end{center}
For the last row the computed expression is
\[
 F_2(t)=\frac{\displaystyle \frac{2}{\beta}
    \left(S+\frac{t}{t-1}\right)\left(1-\frac{t+1}{(t-1)t^2}\right)
     -\frac{4}{t^2}}{\displaystyle t^3/(t^2-1)} .
\]
The denominator is positive since $t>1$. The coefficient of $1/\beta$ is positive on $I$ as
certified by interval evaluation of the parenthesized factor
and positivity of the column. Using the upper bound $\beta$
in place of $\beta_\infty$ therefore proves the required
inequality at $k=2$. Since $\lambda_\infty>13/6$,
\cite[Remark~8.2]{ch} extends the inequality to all $k\ge2$.
The other rows give the remaining hypotheses, so the first
branch would imply $\Gamma(G)>\beta_\infty$.

For $n\ge10$, every graph with $\Gamma(G)\le\beta_\infty<\beta$ has the forced kernel by Lemma~\ref{lem:kernel}. Its forced path cannot branch.
Since $G$ is finite and connected, the extension terminates
with all vertices included, and $G$ is isomorphic to $D+P_{n-4}$.

\section{Small orders and the minimum value}\label{sec:finite}

To enumerate connected subcubic graphs of order up to nine,
start with a singleton and add one vertex to any nonempty
set of up to three vertices of current degree below three.
Every connected graph can be reduced by deleting a leaf of
a spanning tree while keeping the remaining induced graph
connected, so the generation is complete. To remove duplicates,
the certificate refines degree colors by the multiset of colors
of neighbors, then takes the smallest adjacency string over
permutations within the final color classes. A coinciding
string provides an isomorphism and the refinement is invariant
under isomorphism.

For each graph $A$, the minimum and maximum of $(Ay)_i/y_i$
for a positive integer vector $y$ bound the Perron root.
At that root the adjugate of $\lambda I-A$ is a positive
multiple of the matrix $xx^\mathsf{T}$. Interval Horner
evaluation of a column over the spectral bracket yields
a strict positive enclosure of its coordinates, from which
the certificate encloses $\Gamma$. All comparisons use rational
intervals, with a scale of $10^{24}$; the displayed values
are decimal summaries.

\begin{center}
\begin{tabular}{rrlrr}
\toprule
$n$ & Graphs & Unique minimizer & $\Gamma$ (approx.) & Next lower bound\\
\midrule
8 & 194 & $D+P_4$ & 5.297085 & 5.510975\\
9 & 531 & $D+P_5$ & 5.354027 & 5.472771\\
\bottomrule
\end{tabular}
\end{center}
The second-best lower bounds are rounded down for display.
The certificate checks strict separation of the best upper
bound from all other lower bounds at both orders in the table. Each displayed next lower bound also exceeds the upper endpoint of the enclosure of $\beta_\infty$, whereas the finite diamond paths have $\Gamma<\beta_\infty$. Both implications now hold at orders eight and nine, completing Theorem~\ref{thm:classification}.

For $j\ge1$ the following recurrence gives the exact unsquared ratio of $D+P_j$. By Theorem~\ref{thm:classification} it is the minimum at its order whenever $j+4\ge8$. At the
Perron root $\lambda$, set $R_0=0$ and
$R_i=(\lambda-R_{i-1})^{-1}$ for $1\le i\le j$.
Normalize the two diamond vertices of degree three within
$D$ to one. The remaining diamond entries are $2/\lambda$
and $2/(\lambda-R_j)$, the latter at the path attachment.
Each successive path entry is obtained from the preceding
one by multiplying by $R_j,R_{j-1},\ldots,R_1$, respectively.
These formulas follow by eliminating the path from its
endpoint. As $j$ grows the Perron root increases to
$\lambda_\infty$. Indeed, the finite graphs are induced subgraphs
of the infinite graph, and the Rayleigh quotients of the finite
truncations of its square-summable Perron vector tend to
$\lambda_\infty$. At any fixed path position the coordinates
converge to the values in
\eqref{eq:limit}, by the Perron recurrence on the prefix.
The finite path ratios are bounded uniformly above by the
smaller root of $r+r^{-1}=\rho(D+P_1)$: at each finite
$\lambda$ the map $r\mapsto1/(\lambda-r)$ leaves the interval
from zero to its smaller fixed point invariant. This gives
a summable geometric majorant and hence the limiting
unsquared ratio $\sqrt{\beta_\infty}\approx2.3246110794$.

\paragraph{Smaller orders and the threshold boundary.}
For $n=2,\ldots,7$ the same finite enumeration yields the respective unique minimizers $K_2,P_3,K_{1,3},K_3+P_2,K_3+P_3,D+P_3$. The computation visits $1,2,6,10,29,64$ graphs at these orders. At order one the singleton is the only graph. The order-seven conclusion and the competing triangle path are already covered by \cite[Section~6.1]{ch}. In particular $\Gamma(K_3+P_4)\approx5.28092<\beta_\infty$ at order seven, so the threshold characterization cannot start there.

\section*{Reproducibility}

The accompanying numerical archive contains the certificate in
\texttt{checks/certificate.txt}. To run it directly, copy that file to
\texttt{certificate.cjs} and run \texttt{node certificate.cjs} with
Node.js 24. To include the negative controls, run
\texttt{python -I -B check\_all.py} from the extracted archive. The program checks the kernel
counts and rooted survivors, both tail comparisons, and
the exact small-order gaps. The flags
\texttt{--delete-kernel}, \texttt{--flip-edge}, and
\texttt{--bad-upper} give three negative controls, each
expected to terminate with a failed assertion.

\section*{Acknowledgment and license}
This work was carried out using OpenAI Codex on Pangpang Research, an AI4Science platform developed by the author. Codex helped draft and organize the proof, write the certificate, and check its kernel counts and rational bounds.

\noindent This manuscript is licensed under the \href{https://creativecommons.org/licenses/by-sa/4.0/}{Creative Commons Attribution-ShareAlike 4.0 International License (CC BY-SA 4.0)}.

\end{document}